\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage[hidelinks]{hyperref}
\usepackage[margin=1.15in]{geometry}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Aa}{\mathcal A}

\newcommand{\sh}{\operatorname{sh}}

\newcommand{\aKL}{\mathbf a}

\newcommand{\leL}{\leq_L}
\newcommand{\leR}{\leq_R}
\newcommand{\leLR}{\leq_{LR}}

\title[Counterexamples to rank-two Vogan characterizations]{Counterexamples to rank-two Vogan characterizations of Kazhdan--Lusztig cells}
\author{Yifeng Zhang\\
School of Mathematical Sciences\\
South China Normal University\\
{\tt calvinz314159@gmail.com}}

\date{}
\subjclass[2020]{Primary 20C08; Secondary 05E10, 20F55, 20G05.}
\keywords{Kazhdan--Lusztig cells, Vogan invariants, signed permutations, star operations, Robinson--Schensted correspondence}

\begin{document}
\begin{abstract}
Kazhdan--Lusztig cells admit local descent invariants defined through rank-two parabolic subgroups. Two proposed characterizations combine these invariants with the element $a$-function or the two-sided cell. We give finite irreducible counterexamples in types $D_{10}$ and $B_{10}$, using respectively a fork-collapse principle and asymptotic bitableaux. We also establish a direct-product obstruction and an infinite right-angled family for the maps extended from finite rank-two parabolics.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}
The Kazhdan--Lusztig cell decomposition of a Coxeter group \cite{KL,LusztigBook} is often difficult to recover from small parabolic data. In finite type, the descent sets and star operations provide natural combinatorial invariants, and the generalized Vogan constructions have particularly close relations to the domino algorithms of Barbasch and Vogan, Garfinkle, and their successors \cite{BarbaschVogan,GarfinkleI,GarfinkleII,GarfinkleIII,PMG,McGovernD}. Geck and Halls \cite[Conjecture~6.9]{GeckHalls} asked whether the generalized $\widetilde\tau$-invariant together with Lusztig's $a$-value determines the left cell. Bonnaf\'e and Geck \cite[Conjecture~7.5]{BGVogan} proposed a related criterion using the enhanced descent set, the rank-two admissible maps, and the two-sided cell. The asymptotic classification in type $B$ \cite{BI,BonnafeAsym,GIa}, the relative cell theory of Geck \cite{GeckRelative}, and the enlarged Vogan invariants of Howse \cite{Howse} make it possible to distinguish these proposed criteria from stronger invariants. Our examples use ordinary Robinson--Schensted insertion and Knuth equivalence \cite{Knuth,Fulton}, the explicit type $D$ formula for the element $a$-function \cite{BXX}, and, for an infinite example, the cell classification of Belolipetsky \cite{Belolipetsky}. The two finite examples below are independent of conjectural unequal-parameter cell classifications outside the asymptotic range.

For a finite equal-parameter Coxeter group, write $\aKL$ for Lusztig's element $a$-function, $\sim_L,\sim_R,\sim_{LR}$ for its left, right and two-sided cell relations, and $\widetilde\tau$ for the generalized Vogan invariant. In the unequal-parameter setting write $\tau^{\Delta_2,\mathcal R_p}$ for the enhanced rank-two invariant of \cite{BGVogan}. These definitions are made explicit in Section~\ref{sec:prelim}; signed permutations are written in one-line notation. Our main results are the following.
\begin{theorem}[Main results]\label{thm:main}
\begin{enumerate}
\item Geck--Halls Conjecture~6.9 fails for a finite product $D_6\times D_6$ and for the irreducible finite Weyl group $D_{10}$. In the latter example the two elements have $a$-value $12$ and equal $\widetilde\tau$, but their standard $D_7$ right factors have $a$-values $9$ and $10$.
\item Bonnaf\'e--Geck Conjecture~7.5 fails in $B_{10}$ at positive integral weights $L(t)=10$, $L(s_i)=1$. The two elements share a right cell and the full invariant $\tau^{\Delta_2,\mathcal R_p}$, but not a left cell.
\item For the family of rank-two maps extended from finite standard parabolics, the analogous characterization also fails in the right-angled pentagon group. In one right cell there is an infinite family of mutually distinct left cells with the same rank-two invariant.
\end{enumerate}
\end{theorem}
The last assertion uses the indicated interpretation of the rank-two maps in the infinite setting; the finite counterexamples need no such qualification. We do not claim that the ranks of these examples are minimal or that any larger parabolic family is insufficient.

Section~\ref{sec:prelim} recalls the cell conventions, star invariants, ordinary insertion and the necessary finite and right-angled classifications. Section~\ref{sec:counter} proves the product obstruction and the fork-collapse principle and applies them to $D_{10}$. The next section gives the asymptotic $B_{10}$ example, and Section~\ref{subsec:rightangled} treats the infinite family.

\section*{AI disclosure}
During the preparation of this work, OpenAI ChatGPT and Codex were used to assist with literature searches, proof drafting and revision, the development of computational checks, and manuscript preparation.
The computational methods and their verification records are identified in the text and the accompanying archive.
The author is responsible for the content of the submitted manuscript.

\section{Preliminary}\label{sec:prelim}

\subsection{Hecke algebras and cells}

A signed permutation $w=(w_1,\ldots,w_n)$ is a word whose absolute values form a permutation of $1,\ldots,n$. Right multiplication by $t$ negates the first letter, while right multiplication by $s_i$ interchanges positions $i,i+1$. The length $\ell$ is the Coxeter length with respect to these generators; $W_0$ is the trivial group. Let $W_n=W(B_n)$ and let $\Gamma$ be a totally ordered abelian group. A weight function is a map $L:W_n\to\Gamma$ that is additive on length-additive products. It is determined by $a=L(s_i)$ and $b=L(t)$. The symbol $*$ denotes the $\Aa$-linear anti-involution $T_w^*=T_{w^{-1}}$. The same standard and KL definitions apply to general Coxeter systems, also at zero or signed weights; whenever the coefficient group or weight range changes we specify it.

The group ring $\Aa$ has basis $\{v^g:g\in\Gamma\}$ with $v^g v^h=v^{g+h}$. The Hecke algebra has the multiplication rule
\[
 T_sT_w=\begin{cases}
 T_{sw},&\ell(sw)>\ell(w),\\
 T_{sw}+(v^{L(s)}-v^{-L(s)})T_w,&\ell(sw)<\ell(w).
 \end{cases}
\]
In particular, $(T_s-v^{L(s)})(T_s+v^{-L(s)})=0$. The bar involution is semilinear with $\overline{v^g}=v^{-g}$ and $\overline{T_w}=T_{w^{-1}}^{-1}$. Define $\Aa_{<0}$ and $\Aa_{>0}$ as the additive subgroups spanned by monomials of strictly negative and strictly positive exponent, respectively. We use the two bar-invariant bases: $C_w^-$ is congruent to $T_w$ modulo $\sum_{y<w}\Aa_{>0}T_y$, and $C_w^+$ is characterized by
\[
 \overline{C_w^+}=C_w^+,\qquad
 C_w^+\in T_w+\sum_{y<w}\Aa_{<0}T_y.
\]
Here $<$ denotes the strict Bruhat order, defined by the reduced-subword criterion. Both bases exist by the Kazhdan--Lusztig construction \cite{LusztigBook}. The $\Aa$-linear algebra involution $\dagger$, specified by $T_s^\dagger=-T_s^{-1}$, commutes with $*$ and satisfies
\begin{equation}\label{eq:dagger}
 C_w^-=(-1)^{\ell(w)}(C_w^+)^\dagger.
\end{equation}
The two bases therefore give identical preorders. Unless specified otherwise, we abbreviate $C_w^+$ to $C_w$.

Write $h_{x,y,z}$ for the coefficient of $C_z$ in $C_xC_y$. The left preorder $\leL$ is generated by $z\leL y$ whenever $h_{s,y,z}\neq0$ for some simple reflection $s$. The right preorder $\leR$ is defined by right multiplication and the two-sided preorder $\leLR$ is generated by both. The equivalence relations obtained by requiring comparison in both directions are written $\sim_L$, $\sim_R$, and $\sim_{LR}$. Their classes are the left, right, and two-sided cells. For a left cell $\mathfrak l$, let $V_{\mathfrak l}$ be its cell module: the quotient of the span of the $C_w$ lying weakly below $\mathfrak l$ by the span of those lying strictly below it. Its distinguished coordinate basis is indexed by $w\in\mathfrak l$. The definition for a two-sided cell gives a bimodule quotient. We call a submodule \emph{coordinate} when it is spanned by a subset of the indicated basis. The same terminology is used for subquotients of coordinate modules, with their inherited bases.

\subsection{Star invariants and ordinary insertion}\label{subsec:voganprelim}

For a finite equal-parameter group with weights normalized to one, write $h_{x,y,z}$ for the coefficient of $C_z^+$ in $C_x^+C_y^+$. Lusztig's element function is $\aKL(z)=\max_{x,y}\deg_v h_{x,y,z}$, with zero coefficients omitted. It is constant on a left cell in the finite equal-parameter case by \cite{LusztigBook}. We use the same Coxeter generators as in the previous subsection; the type $D$ convention is given below.

A Coxeter system is called \emph{right-angled} if its off-diagonal Coxeter entries are two or infinity. For any Coxeter group $W$, let $\mathcal R(w)=\{s\in S: \ell(ws)<\ell(w)\}$. For $m(s,t)=3$ the right star map on $\mathcal D_R(s,t)=\{w:|\mathcal R(w)\cap\{s,t\}|=1\}$ sends $w$ to the unique member of $\{ws,wt\}$ lying in the same domain, and is an involution. Write $\sigma_{ij}$ for this operation on the simple reflections with indices $i,j$. More generally for finite $m(s,t)\geq3$, the right $\{s,t\}$-strings in a parabolic coset have length $m(s,t)-1$, and the generalized star reverses each string. The invariant $\widetilde\tau$ of \cite{GeckHalls} is equality of descent sets after every word of generalized star operations, including the empty word; a word is admissible if each successive operation is defined. Equality means that the domains of all such words and the descent-set outputs agree. In simply laced type this uses just the ordinary right stars. Conjecture~6.9 of \cite{GeckHalls} asserts that equality of $\aKL$ and $\widetilde\tau$ suffices for left-cell equivalence in finite equal-parameter Coxeter groups.

The unequal-parameter invariant of \cite[Examples~6.3, 6.6, Definition~7.1 and Example~7.4]{BGVogan} instead uses the enhanced descent set
\[
 S^p=S\cup\{sts:s,t\in S,\ L(t)>L(s)>0\},\qquad
 \mathcal R_p(w)=\{r\in S^p:\ell(wr)<\ell(w)\},
\]
and the family $\Delta_2$ of admissible maps constructed on the rank-two standard parabolic subgroups and extended using minimal coset representatives. These maps are total, with the identity on the complement of their nontrivial domains. Its invariant $\tau^{\Delta_2,\mathcal R_p}$ records the enhanced descent set after all words of these extended maps, including the identity. Conjecture~7.5 of \cite{BGVogan} asserts that equality of this invariant together with membership in the same two-sided cell suffices for left-cell equivalence. For type $B_n$ with $b>a>0$, the nontrivial enhanced descent tests are the ordinary adjacent comparisons and the signs of the first two letters. The nontrivial maps are the ordinary Knuth involutions on three consecutive letters and the map interchanging the first two letters when their signs differ. Indeed, the $I_2(4)$ subgroup generated by the light generator $s_1$ and heavy generator $t$ has longest element $w_0^{(2)}$. The unequal map of \cite[Example~6.6]{BGVogan} fixes $1,w_0^{(2)},s_1,w_0^{(2)}s_1$ and right-multiplies the other four elements by $s_1$. In signed notation the fixed set consists of the pairs with equal signs and the other four have opposite signs. A minimal representative of a right $B_2$ factor is increasing and positive at its first two positions, so extension preserves the sign test and swaps exactly those two positions when required. All remaining noncommuting pairs are of type $A_2$, and commuting pairs contribute no nontrivial map. The extra reflection $s_1ts_1$ negates position two; its length descent test is negativity at that position. For an arbitrary infinite Coxeter group we consider the family of maps actually defined on finite rank-two parabolics in the cited construction; in particular we do not add operators on infinite dihedral subgroups. This last convention is relevant only to the infinite example.

Write $P_A(w),Q_A(w)$ for the ordinary row-insertion Robinson--Schensted correspondence of a word of distinct ordered letters (not its domino insertion). Row insertion replaces the leftmost larger letter in a row and bumps it to the next row, or appends when there is no larger letter. The recording tableau labels the newly appended box by the insertion time. Removing a corner in inverse row insertion bumps its entry upwards by replacing the rightmost smaller letter in each preceding row. The Knuth equivalence class of a word is exactly the set of words with its ordinary insertion tableau; the elementary Knuth involution acts on the recording tableau by the same elementary dual-equivalence involution for every insertion tableau of that shape \cite{Knuth,Fulton}. The ordinary descents of the word are the descents of its recording tableau. The map $\rho(w)=(-w_n,\ldots,-w_1)$ conjugates the Knuth involutions to Knuth involutions, since it reverses both positions and alphabet order.

For even signed permutations in $W(D_n)$ we use the simple reflection $s_0$ which right-multiplies by swapping the first two letters and negating them, with $s_i$ the adjacent transposition for $i\geq1$. The fork is $s_0,s_1$ adjacent to $s_2$. The right descents are given by $s_0\in\mathcal R(w)$ if $w_1+w_2<0$, and $s_i\in\mathcal R(w)$ if $w_i>w_{i+1}$. For type $D$ with all simple weights normalized to one, we use the formula of Bai, Xiao and Xie \cite[Theorem~1.3]{BXX}:
\begin{equation}\label{eq:D-a}
 \aKL(w)=\sum_{i\geq1}(i-1)\lambda_i^{\mathrm{ev}},\quad
 \lambda=\sh P_A(\rho(w)w),\qquad
 \lambda_i^{\mathrm{ev}}=\#\{j\leq\lambda_i:i+j\equiv0\pmod2\}.
\end{equation}
Here $\rho(w)w$ means concatenation of words, not group multiplication. We use the signed-permutation convention of \cite[\S3]{BXX}, in which the special generator is at the first two positions in type $D$. For a right standard parabolic factor $\operatorname{pr}_I(w)=u$ in $w=xu$ with $x$ a minimal representative, left-cell equivalence implies left-cell equivalence of the factors \cite{GeckRelative,GeckHalls}. The analogous statement for right cells follows by inversion. We will also use the converse propagation on the other side: if $x,x'\in W_I$ belong to the same left cell of $W_I$ and $z$ is minimal in its right coset $W_I z$, then $xz$ and $x'z$ belong to the same ambient left cell. Indeed, the relative canonical basis of \cite{GeckRelative} has leading coset term $C_xT_z$, and left multiplication by the parabolic Hecke algebra preserves the standard right-coset coordinates. Comparing the leading coset coefficients propagates every left preorder step. In particular, restricting the ambient relation to the parabolic subgroup itself recovers its cell relation.

For asymptotic type $B$ ($b>(n-1)a$), signed Robinson--Schensted insertion splits the positive letters and the absolute values of the negative letters into two ordinary insertions, recording each with its actual position labels; denote the resulting bitableaux by $P_B,Q_B$. The left and right cells are the recording and insertion bitableau fibres, and the two-sided cells are the bitableau shape fibres \cite{BI,BonnafeAsym}. This gives an independent, established cell classification for the finite unequal-parameter counterexample below.

For the right-angled pentagon group
\[
 W=\langle s_1,\ldots,s_5\mid s_i^2=1,\ s_is_{i+1}=s_{i+1}s_i\rangle,
\]
subscripts are read modulo five, and there are no other commutations. A segment of a reduced expression is a maximal uniquely expressed subword which occurs in every reduced expression in the sense of \cite{Belolipetsky}. For this group Belolipetsky's classification \cite[Theorem~5.3, Corollary~5.5]{Belolipetsky} gives, in the case needed here, distinguished involutions of the form $u st u^{-1}$ for distinct commuting $s,t$ with $u$ a segment of this reduced word. There is exactly one distinguished involution per left cell. We only use the second, two-commuting-generator case of the classification. In particular, there are infinitely many left cells but only three two-sided cells (\cite[Corollary~5.7]{Belolipetsky}).

\section{The equal-parameter obstruction}\label{sec:counter}

The finite counterexamples use the established cell theory, elementary star maps and the type $D$ element $a$-formula of \cite{BXX}. We first record the product obstruction and then give irreducible examples.

\subsection{A direct-product obstruction to Geck--Halls Conjecture~6.9}

\begin{proposition}\label{prop:productobstruction}
For finite equal-parameter Coxeter systems $W_1,W_2$ and $w=(w_1,w_2)$, the element $a$-value is $\aKL(w_1)+\aKL(w_2)$. Left-cell equivalence and equality of $\widetilde\tau$ are both coordinatewise. In particular, if a finite group $G$ has distinct left cells sharing the same $\widetilde\tau$, then Geck--Halls Conjecture~6.9 fails in $G\times G$.
\end{proposition}
\begin{proof}
The Hecke algebra and canonical basis are tensor products. Thus the structure constant with three product indices is the product of the two component structure constants. Taking the largest Laurent degree gives the additivity of $\aKL$. Left multiplication by simple generators changes only one factor, which proves the assertion about left cells. The descent sets in the product are the disjoint unions of those of the factors, and every noncommuting rank-two standard subsystem lies in a single factor. The allowed star words consequently act coordinatewise, which proves the assertion about $\widetilde\tau$.

Now let $x,y\in G$ have equal $\widetilde\tau$ and distinct left cells. The pair $(x,y),(y,x)$ in $G\times G$ has equal total $a$-values and equal $\widetilde\tau$ but is not left equivalent, by the coordinatewise statements.
\end{proof}

\begin{theorem}\label{thm:D6}
There is a pair with equal $\widetilde\tau$ and different $a$-values in $W(D_6)$. In particular $W(D_6)\times W(D_6)$ gives an explicit counterexample to the general finite version of Geck--Halls Conjecture~6.9.
\end{theorem}
\begin{proof}
Set $x=x_1,y=y_1$ in the following table. The table uses the five pairs of signed permutations $x_i,y_i$ and the five star maps corresponding to the edges of the $D_6$ diagram. Descents are identified with their indices $0,1,\ldots,5$. A dash indicates that a star is not defined. A numerical entry $j$ in a star column means that both entries of the pair map to the corresponding entries of pair $j$.
\[
\begin{array}{c|r@{\,}l|r@{\,}l}
\toprule
 i&\multicolumn{2}{c|}{x_i}&\multicolumn{2}{c}{y_i}\\
\midrule
1&\multicolumn{2}{c|}{(-1,-2,4,3,6,5)}&\multicolumn{2}{c}{(-1,-5,2,-4,6,-3)}\\
2&\multicolumn{2}{c|}{(-1,4,-2,3,6,5)}&\multicolumn{2}{c}{(-1,2,-5,-4,6,-3)}\\
3&\multicolumn{2}{c|}{(-1,-2,4,6,3,5)}&\multicolumn{2}{c}{(-1,-5,2,6,-4,-3)}\\
4&\multicolumn{2}{c|}{(-1,4,-2,6,3,5)}&\multicolumn{2}{c}{(-1,2,-5,6,-4,-3)}\\
5&\multicolumn{2}{c|}{(-1,4,6,-2,3,5)}&\multicolumn{2}{c}{(-1,2,6,-5,-4,-3)}\\
\bottomrule
\end{array}
\]
\[
\begin{array}{c|c|ccccc}
\toprule
 i&\mathcal R(x_i)=\mathcal R(y_i)&\sigma_{02}&\sigma_{12}&\sigma_{23}&\sigma_{34}&\sigma_{45}\\
\midrule
1&\{0,1,3,5\}&2&2&2&3&3\\
2&\{2,5\}&1&1&1&-&4\\
3&\{0,1,4\}&4&4&-&1&1\\
4&\{2,4\}&3&3&5&5&2\\
5&\{3\}&-&-&4&4&-\\
\bottomrule
\end{array}
\]
Each entry follows from the two signed-permutation descent tests of Section~\ref{subsec:voganprelim} and the unique star neighbor. For example on pair $1$ the star for $\{0,2\}$ swaps positions two and three, giving pair $2$; the star for $\{3,4\}$ swaps positions four and five, giving pair $3$. The table supplies a closed relation under all admissible synchronous star operations. Each row is an exact finite certificate; no bound on the number of star moves is imposed. By induction on the length of an arbitrary star word, it proves $\widetilde\tau(x)=\widetilde\tau(y)$, without any bound on the length of the word.

Ordinary row insertion on the doubled words $\rho(x)x,\rho(y)y$ gives shapes $(5,5,1,1)$ and $(5,3,3,1)$, respectively. Their even-square row counts are $(3,2,1,0)$ and $(3,1,2,0)$, so \eqref{eq:D-a} gives $\aKL(x)=4$ and $\aKL(y)=5$. In particular they are not in one left cell. Now set $u=(x,y)$ and $v=(y,x)$ in $W(D_6)\times W(D_6)$. Proposition~\ref{prop:productobstruction} gives
\[
 \aKL(u)=\aKL(v)=9,\qquad \widetilde\tau(u)=\widetilde\tau(v),\qquad u\not\sim_L v.
\]
This proves the claimed counterexample.
\end{proof}

\subsection{An irreducible counterexample in type \texorpdfstring{$D_{10}$}{D10}}

A vector of $a$-values, one for each irreducible factor, would repair the direct-product loss of information in Proposition~\ref{prop:productobstruction}. The next counterexample shows that the problem is not confined to products.

\begin{lemma}[Collapse of the fork]\label{lem:fork}
For an even signed permutation $w$, let $\mathcal K(w)$ be its ordinary Knuth class (on the ordered alphabet of signed integers). Suppose that for every $u\in\mathcal K(w)$ the first letter is a fixed constant and $|u_1|<|u_2|$. Then on $\mathcal K(w)$ the right descents at $s_0,s_1$ agree, and on the common domain the two stars $\sigma_{02},\sigma_{12}$ agree. Moreover this Knuth class is stable under every type $D$ right star.
\end{lemma}
\begin{proof}
If $u_2>0$ then both $u_1+u_2>0$ and $u_1<u_2$; if $u_2<0$ both inequalities reverse. Thus the two fork descents agree. The ordinary stars $\sigma_{i,i+1}$ with $i\geq1$ are Knuth moves and preserve the class. On the common domain of the two fork stars, the ordinary star $\sigma_{12}$ cannot act by interchanging positions one and two, since the first letter is constant throughout the class and the letters are distinct. It must therefore be right multiplication by $s_2$. After that operation the fork descents still agree. The unique neighbor property of an $A_2$ star implies $\sigma_{02}(u)=us_2=\sigma_{12}(u)$. This proves all assertions.
\end{proof}

\begin{corollary}\label{cor:forktau}
Suppose $x,y\in W(D_n)$ satisfy the hypotheses of Lemma~\ref{lem:fork} in their respective ordinary Knuth classes and $Q_A(x)=Q_A(y)$. Then $\widetilde\tau(x)=\widetilde\tau(y)$.
\end{corollary}
\begin{proof}
For an ordinary right star the equality of recording tableaux is preserved under synchronous operation, since the recording-tableau move is independent of the insertion tableau. The adjacent descents are equal. The additional fork descents and star operations duplicate those of the ordinary star system by Lemma~\ref{lem:fork}. Thus equality is preserved under every admissible star word, and the domains of these words are the same. This is the defining equality of the invariant.
\end{proof}

\begin{theorem}[Irreducible equal-parameter counterexample]\label{thm:D10}
In $W(D_{10})$ put
\begin{align*}
 x&=(-1,-5,4,9,8,-6,-3,2,10,7),\\
 y&=(-4,-8,5,7,6,-9,-1,2,10,3).
\end{align*}
Then $\aKL(x)=\aKL(y)=12$ and $\widetilde\tau(x)=\widetilde\tau(y)$, but $x\not\sim_L y$. Thus Geck--Halls Conjecture~6.9 fails already for an irreducible finite Weyl group.
\end{theorem}
\begin{proof}
Both signed permutations have an even number of negative letters. Their ordinary recording tableaux agree, and are
\[
 Q_A(x)=Q_A(y)=
 \begin{array}{rrrr}1&3&4&9\\2&5&8&10\\6&7\end{array}.
\]
The ordinary insertion tableaux of their reverse-negated words are, respectively,
\[
 U=\begin{array}{rrrr}-10&-9&-4&1\\-8&-2&3&5\\-7&6\end{array},\qquad
 V=\begin{array}{rrrr}-10&-7&-5&4\\-6&-2&1&8\\-3&9\end{array}.
\]
Since $\rho$ preserves Knuth equivalence, the possible first two letters in either class can be read by two successive inverse row insertions from $U$ or $V$: negate the two output letters in their deletion order. The shape $(4,4,2)$ has initial removable corners at rows two and three, and after the first deletion the possible row indices of the second deletion are exactly those listed below. The row and the length of that row identify the removed corner.
\[
\begin{array}{c|cc}
\toprule
\text{deletion rows}&(u_1,u_2)\text{ in }\mathcal K(x)&(v_1,v_2)\text{ in }\mathcal K(y)\\
\midrule
(2,1)&(-1,-5)&(-4,-8)\\
(2,2)&(-1,4)&(-4,5)\\
(2,3)&(-1,4)&(-4,5)\\
(3,2)&(-1,-5)&(-4,-8)\\
(3,3)&(-1,9)&(-4,7)\\
\bottomrule
\end{array}
\]
For instance removing row two's corner of $U$ sends $5$ into row one, replacing $1$, which is the first output; the next inverse deletion in row one outputs $5$. Thus the first pair in that row case is $(-1,-5)$. The other entries use the same inverse row rule. This enumerates all possible first two letters because every ordinary recording tableau of the given shape can be used with a fixed insertion tableau. The first letters are constant in the respective classes and are strictly smaller in absolute value than all their possible second letters. By Corollary~\ref{cor:forktau}, the full $D$ star invariant agrees.

It remains to compare the global and local $a$-values. Let $I=\{s_0,s_1,\ldots,s_6\}$, a standard parabolic of type $D_7$. The first seven letters of each signed permutation have even sign parity, so the right parabolic projection is obtained by standardizing their absolute values while retaining the signs. To see this, the minimal representative has those absolute values in increasing order, all positive in these seven positions; it acts by that increasing relabeling on the even signed parabolic factor. Thus
\begin{align*}
 x_I&=(-1,-4,3,7,6,-5,-2),\\
 y_I&=(-2,-6,3,5,4,-7,-1).
\end{align*}
Use ordinary row insertion on the doubled words for $x,y,x_I,y_I$. The shapes and their even-square row counts give the following evaluations of \eqref{eq:D-a}.
\[
\begin{array}{c|c|c|r}
\toprule
 w&\sh P_A(\rho(w)w)&(\lambda_i^{\mathrm{ev}})_i&\aKL(w)\\
\midrule
 x&(7,5,5,1,1,1)&(4,2,3,0,1,0)&12\\
 y&(7,7,2,2,1,1)&(4,3,1,1,1,0)&12\\
 x_I&(5,3,3,1,1,1)&(3,1,2,0,1,0)&9\\
 y_I&(5,3,2,2,1,1)&(3,1,1,1,1,0)&10\\
\bottomrule
\end{array}
\]
If $x\sim_L y$ then their right parabolic factors would be left equivalent by the projection property of Section~\ref{subsec:voganprelim}. Their parabolic $a$-values would therefore be equal, contrary to the last two entries of the table. This proves $x\not\sim_L y$.
\end{proof}

\begin{remark}
The proof explains the role of the fork rather than merely providing a pair of equal numerical invariants. On certain ordinary Knuth classes the two fork ends carry duplicate information. A global $a$-value does not recover the missing parabolic information. More generally, the same construction produces a counterexample whenever two classes satisfy Lemma~\ref{lem:fork}, the ordinary recording tableaux and global $a$-values agree, and a standard parabolic $a$-value differs. One can also obtain the following necessary refinement of the proposed invariant: for every standard parabolic $W_I$ and every admissible synchronous star word $\sigma$, the two values $\aKL(\operatorname{pr}_I(\sigma(x)))$ and $\aKL(\operatorname{pr}_I(\sigma(y)))$ must agree if $x\sim_L y$. This follows by applying the parabolic projection theorem after the cell-preserving star maps. Theorem~\ref{thm:D10} distinguishes the example with a single such parabolic test; it makes no assertion that all these tests are sufficient in general.
\end{remark}

\section{A finite unequal-parameter counterexample to Bonnaf\'e--Geck Conjecture~7.5}

\begin{theorem}\label{thm:B10}
Let $W=W(B_{10})$ with $L(t)=10$, $L(s_i)=1$. Put
\begin{align*}
 x&=(10,8,6,9,7,-1,4,-3,-2,5),\\
 y&=(8,6,4,10,9,-1,7,-3,-2,5).
\end{align*}
Then $x\sim_R y$ and $\tau^{\Delta_2,\mathcal R_p}(x)=\tau^{\Delta_2,\mathcal R_p}(y)$, but $x\not\sim_L y$. In particular Bonnaf\'e--Geck Conjecture~7.5 fails for positive integral weights on a finite irreducible Weyl group, even if the same two-sided cell hypothesis is strengthened to membership in the same right cell.
\end{theorem}
\begin{proof}
The parameter is asymptotic, so use the signed insertion bitableaux of Section~\ref{subsec:voganprelim}. Inserting the positive subsequences and the absolute values of the negative subsequences gives the same insertion pair for $x$ and $y$:
\[
 P^+=\begin{array}{rr}4&5\\6&7\\8&9\\10\end{array},\qquad
 P^-=\begin{array}{rr}1&2\\3\end{array}.
\]
Here the superscripts $+$ and $-$ denote the two tableau components, not the KL basis conventions. The recording pairs have common negative component $\begin{array}{rr}6&8\\9\end{array}$, but their positive components differ:
\[
 Q^+(x)=\begin{array}{rr}1&4\\2&5\\3&10\\7\end{array},\qquad
 Q^+(y)=\begin{array}{rr}1&4\\2&5\\3&7\\10\end{array}.
\]
Thus $x$ and $y$ are in the same right cell of shape $((2,2,2,1),(2,1))$, and not in the same left cell.

We now prove equality of the full rank-two invariant, not just of the ordinary descent set. Let $J$ be the map interchanging the first two letters when they have opposite signs and fixing the word otherwise, and let $K_i$ be the ordinary Knuth involution on positions $i,i+1,i+2$ (fixing the word outside its star domain). These are all the nontrivial extended rank-two maps in this parameter range. Write
\[
 U=\begin{array}{rrr}-10&-8&1\\-9&-6\\-7&-4\\-5&3\\2\end{array},\qquad
 V=\begin{array}{rrr}-10&-8&3\\-9&-6\\-7&-4\\-5&1\\2\end{array}.
\]
Ordinary insertion of $\rho(x)$ and $\rho(y)$ gives these two insertion tableaux and the common recording tableau
\[
 \begin{array}{rrr}1&2&3\\4&5\\6&8\\7&9\\10\end{array}.
\]
Consider the relation $\mathcal C$ of pairs $(u,v)$ with
\[
 P_A(\rho(u))=U,\quad P_A(\rho(v))=V,\quad Q_A(\rho(u))=Q_A(\rho(v)).
\]
It contains $(x,y)$ and is closed under the synchronous ordinary Knuth maps: conjugation by $\rho$ turns a Knuth map into another Knuth map, preserving both insertion tableaux and changing the common recording tableau by the same involution. In particular all adjacent descent comparisons for $u,v$ agree.

To control $J$ and the enhanced descent tests, the two inverse deletions from $U,V$ again suffice. Their common shape is $(3,2,2,2,1)$. Initial corner rows are one, four, five; the two consecutive deletion rows, output pairs for the original word, and rows after applying $J$ are as follows.
\[
\begin{array}{c|c|c|c}
\toprule
\text{deletion rows}&(u_1,u_2)&(v_1,v_2)&\text{deletion rows after }J\\
\midrule
(1,4)&(-1,8)&(-3,8)&(4,1)\\
(1,5)&(-1,10)&(-3,8)&(5,1)\\
(4,1)&(8,-1)&(8,-3)&(1,4)\\
(4,3)&(8,6)&(8,6)&(4,3)\\
(4,5)&(8,10)&(8,10)&(4,5)\\
(5,1)&(10,-1)&(8,-3)&(1,5)\\
(5,4)&(10,8)&(8,6)&(5,4)\\
\bottomrule
\end{array}
\]
The signs in each position agree in the two output columns, which establishes equality of the two extra sign tests in $\mathcal R_p$. To verify the last column, for each opposite-sign pair the two indicated inverse deletions may be performed in either order and yield the same remaining insertion tableau for each of $U$ and $V$, with their two output letters reversed. For example for rows $1,5$, inverse row insertion in $U$ removes the last letter $1$ of row one, then bumps $2$ from row five successively upward. The remaining tableau is
\[
 \begin{array}{rr}-9&-8\\-7&-6\\-5&-4\\2&3\end{array},
\]
with outputs $1,-10$. Deleting rows $5,1$ instead leaves that same tableau and outputs $-10,1$. For $V$ the analogous remaining tableau is
\[
 \begin{array}{rr}-10&-6\\-9&-4\\-7&1\\-5&2\end{array},
\]
with outputs $3,-8$ for rows $1,5$ and $-8,3$ in the reverse order. The other opposite-sign pair of rows $1,4$ is checked by the identical two inverse insertions. The same-sign cases are fixed. This supplies the claimed last column: swapping the first two signed letters interchanges the last two insertions of the reverse-negated word, keeps the insertion tableau, and permutes the final two recording boxes as specified. It follows that $(J(u),J(v))\in\mathcal C$ whenever $(u,v)\in\mathcal C$.

The relation $\mathcal C$ is therefore closed under every synchronous generator of $\Delta_2$, and every pair in it has the same enhanced right descent set. Induction on an arbitrary word in the generators proves equality of $\tau^{\Delta_2,\mathcal R_p}$ at $(x,y)$. Together with the signed bitableaux, this proves all assertions of the theorem.
\end{proof}

\begin{remark}
The two counterexamples use different mechanisms: the collapse of a fork in equal-parameter type $D$, and failure of local sign and Knuth data to recover a signed recording bitableau in asymptotic type $B$. The latter does not contradict the stronger Vogan-class results of Howse \cite{Howse}, which use a larger family of parabolic operations and descent data. In particular the example concerns the original rank-two family $\Delta_2$, not every possible system of admissible maps.
\end{remark}

\section{An infinite right-angled family}\label{subsec:rightangled}

There is an additional obstruction outside the finite setting. We state this one for the family of maps on finite rank-two parabolic subgroups in the construction of \cite{BGVogan}, as specified in Section~\ref{subsec:voganprelim}. It does not concern hypothetical additional maps on infinite dihedral subgroups.

In the equal-parameter right-angled case, the enhanced descent set reduces to the ordinary one. Every finite rank-two parabolic subgroup is $C_2\times C_2$; its map in \cite[Example~6.3]{BGVogan} is the identity, since swapping its two generators and then multiplying by its longest element fixes each generator. All extended finite rank-two maps are therefore the identity, and the invariant reduces to $\mathcal R$. Consequently, if a finite-rank right-angled group has finitely many two-sided cells and infinitely many left cells, the descent set together with the two-sided cell cannot determine its left cell.

The following explicit example uses a known right-angled cell classification. Take the right-angled pentagon group
\[
 W=\langle s_1,\ldots,s_5\mid s_i^2=1,\ s_is_{i+1}=s_{i+1}s_i\rangle,
\]
with subscripts read modulo five and no other commutations. It is irreducible as a Coxeter system.

\begin{proposition}\label{prop:RA}
In the right-angled pentagon group with all weights one, let $u_k=s_4(s_1s_4)^k$ and $x_k=s_1s_2u_k$ for $k\geq0$. All $x_k$ lie in a single right cell, have right descent set $\{s_4\}$, and are pairwise inequivalent in left cells. Thus the rank-two characterization also fails for this interpretation in an irreducible infinite Coxeter group.
\end{proposition}
\begin{proof}
There are exactly two reduced expressions for $x_k$, namely $s_1s_2u_k$ and $s_2s_1u_k$: in a right-angled Coxeter group the only braid moves are commutations, and neither of the first two generators commutes with $s_4$, while the alternating tail uses noncommuting generators. Hence every expression ends in $s_4$, giving the stated descent set. Similarly $x_ks_1$ and $x_ks_1s_4=x_{k+1}$ have strictly increasing lengths and right descent sets $\{s_1\}$ and $\{s_4\}$. In equal parameters, length difference one and incomparable right descent sets give the two opposing right preorder steps (the lower element has KL coefficient $\mu=1$ in the higher one). Thus $x_k\sim_R x_ks_1\sim_R x_{k+1}$.

Set $d_k=u_k^{-1}s_1s_2u_k$. The word $u_k$ is a palindrome, and the only two reduced expressions of $d_k$ differ by the central commute of $s_1,s_2$. In particular $u_k$ is a segment and $\ell(d_k)=4k+4$. The cited classification makes $d_k$ a distinguished involution. By prepending successively the letters of $u_k^{-1}$ to $x_k$, the left descent set changes first from $\{s_1,s_2\}$ to $\{s_4\}$ and then alternates between $\{s_1\}$ and $\{s_4\}$. Each step increases length by one and has incomparable left descent sets, so the left version of the same KL edge property gives $x_k\sim_L d_k$. Distinct $k$ give distinct distinguished involutions and hence distinct left cells. Since all $x_k$ also have the same descent set and right cell, they have the required equal invariant under the finite rank-two map convention. This proves the proposition.
\end{proof}

\begin{example}
The first two words are $s_1s_2s_4$ and $s_1s_2s_4s_1s_4$. Their distinguished involutions are $s_4s_1s_2s_4$ and $s_4s_1s_4s_1s_2s_4s_1s_4$, with lengths four and eight. This is the smallest pair in the displayed infinite family, with no need to identify other left-cell representatives.
\end{example}

\end{document}